\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Extremal sine sums with positive frequencies},
  pdfauthor={Jia Chiyue},
  pdfsubject={Exact minima, rational sublevels and finite certificates},
  pdfkeywords={sine sums, trigonometric polynomials, rational subspaces, torsion cosets, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\pos}{\R_{>0}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\CT}{CT}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sing}{Sing}
\title[Extremal sine sums]{Extremal sine sums with positive frequencies}
\author[\NoCaseChange{Jia Chiyue}]{\NoCaseChange{\normalsize Jia Chiyue}}
\date{}
\begin{document}
\begin{abstract}
We minimize the supremum of a sum of \(n\) sines over all positive real
frequencies, allowing repetitions. For every \(n\) the minimum is algebraic
and is attained at a positive integer tuple. We give a terminating algorithm
which isolates its value and describes all real minimizers by finitely many
systems of homogeneous integer equations. The proof combines a finite
descent on subtori with a decision procedure for torsion points on
maximizing level sets. Each branch uses at most \(n-1\) proper hyperplane
restrictions. Independently, even moments yield a formula with an explicit
error bound and a sequence of finite descriptions that stabilizes to the
equality set. We determine the minimizers through four terms and describe
a Lean~4 formalization of the general algorithm and the small cases.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

For \(a=(a_1,\ldots,a_n)\in\R^n\) put
\begin{equation}\label{def:peak}
 S_a(x)=\sum_{j=1}^n\sin(a_jx),\qquad
 A(a)=\sup_{x\in\R}S_a(x),\qquad
 M_n=\inf_{a\in\pos^n} A(a).
\end{equation}
Oddness gives \(A(a)=\sup_x|S_a(x)|\). The peak is invariant under
permutation and common positive dilation. We write \(a\sim b\) for
equivalence under these operations. The entries of \(a\) may coincide.

The peak is sensitive to exact arithmetic relations. Two frequencies
with irrational ratio give peak \(2\) by density of the phase orbit,
whereas the ratio \(1:3\) gives \(8/(3\sqrt3)\). The classical sine-sum problem asks for bounds as the
number of distinct positive integer frequencies grows. See Bourgain
\cite{Bourgain}, Konyagin \cite{Konyagin} and Hu \cite{Hu}. We consider
the exact value at a prescribed number of terms, with multiplicities,
and ask which real tuples attain it.

\begin{theorem}\label{thm:main}
A terminating algorithm takes any integer \(n\ge1\) and returns
\begin{enumerate}
\item a tuple \(b\in\Z_{>0}^n\) with \(A(b)=M_n\),
\item a nonzero \(p\in\Q[X]\) and rational numbers \(\ell<u\) such that
\(M_n\in(\ell,u)\) is the unique real zero of \(p\) in \([\ell,u]\),
\item integer matrices \(R_1,\ldots,R_s\) with \(n\) columns such that, for all positive \(a\),
\begin{equation}\label{eq:equality}
 A(a)=M_n \quad\Longleftrightarrow\quad
 a\in\bigcup_{\nu=1}^s\ker_{\R}R_\nu .
\end{equation}
\end{enumerate}
Every space in the output contains a positive integer minimizer. The
hyperplane descent used to certify the minimum has at most \(n-1\)
edges on each branch.
\end{theorem}

A gap above each prescribed threshold yields attainment. The computation
of the minimum requires a further step. We must decide when every
admissible integer circle on a torus meets a maximizing level.
Sections~\ref{sec:descent} and~\ref{sec:torsion} give this decision and
the resulting recursion.

There is also a formula involving only finite tables of integers.
Let \(r\ge1\), set \(H=n(2r)^{n-1}\) and write
\(\B_{n,r}=\{1,\ldots,H\}^n\). For a Laurent polynomial, \(\CT\)
denotes its constant coefficient. Define
\begin{align}
 W_r(b)&=(-1)^r\CT\left[\left(\sum_{j=1}^n(Z^{b_j}-Z^{-b_j})\right)^{2r}\right],
 \qquad C_{n,r}=\min_{b\in\B_{n,r}}W_r(b),\label{eq:score}\\
 L_{n,r}&=\tfrac12 C_{n,r}^{1/(2r)},\qquad
 \rho_{n,r}=(2r+1)^{n/(2r)}.\label{eq:L}
\end{align}
Introduce the rational spaces and their union
\begin{equation}\label{eq:V}
 V_r(b)=\bigcap_{\substack{h\in\Z^n,\ \norm h_1\le 2r\\ h\cdot b=0}}
 h^\perp,\qquad
 \U_{n,r}=\bigcup_{\substack{b\in\B_{n,r}\\
                   W_r(b)\le (2r+1)^n C_{n,r}}} V_r(b).
\end{equation}

\begin{theorem}\label{thm:mom}
For all \(n,r\ge1\),
\begin{equation}\label{eq:moment}
 L_{n,r}\le M_n\le\rho_{n,r}L_{n,r},
 \qquad M_n=\lim_{r\to\infty}L_{n,r}.
\end{equation}
For every \(a\in\pos^n\),
\[
 A(a)=M_n \quad\Longleftrightarrow\quad
 a\in\bigcap_{r\ge1}\U_{n,r}.
\]
For fixed \(n\) there is an \(r_0\) such that for every \(r\ge r_0\)
the single set \(\U_{n,r}\cap\pos^n\) is already the entire minimizing
set. In particular, every least-score tuple in the box is then optimal.
\end{theorem}

The table lists the first four minima. Section~\ref{sec:small} gives
the algebraic numbers isolated by the two open intervals.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
\(n\)& \(M_n\) or an isolating interval & Minimizers up to \(\sim\)\\
\midrule
1& \(1\)& \((1)\)\\
2& \(8/(3\sqrt3)\)& \((1,3)\)\\
3& \((1.947116658104,\ 1.947116658105)\)& \((1,3,7)\)\\
4& \((2.392265784414,\ 2.392265784415)\)& \((1,3,7,17)\)\\
\bottomrule
\end{tabular}
\end{center}
In fact the last two rows are rigid on the larger sublevels
\(A\le2\) and \(A\le12/5\), respectively.

\section{Rational sublevels and attainment}\label{sec:gaps}

Write \(\T=\R/\Z\) and \(e(t)=\exp(2\pi i t)\). If \(V\subseteq\R^n\)
is a rational linear space of dimension \(d\), take as columns of \(B\)
a basis of \(V\cap\Z^n\). Write \(b_j\) for its rows and put
\begin{equation}\label{eq:torus}
 F_B(\theta)=\sum_{j=1}^n\sin(2\pi b_j\cdot\theta),\qquad
 u_B=\max_{\theta\in\T^d}F_B(\theta).
\end{equation}
For \(v\in\R^d\), \(F_B(tv)=S_{Bv}(2\pi t)\), whence \(A(Bv)\le u_B\).
The finiteness principle underlying the next result is related to
Lawrence's theorem on maximal closed subgroups of a torus avoiding a
given open set \cite{Lawrence}. We give a Fourier argument that also
produces the strict gap used below.

\begin{lemma}[Exceptional hyperplanes]\label{lem:open}
Let \(g\) be a real-valued trigonometric polynomial on \(\T^d\) with
\(\max g>0\). A finite family \(E(g)\) of proper rational hyperplanes
in \(\R^d\) has the following property. For each \(v\) outside their
union, \(g(tv)>0\) for some \(t\in\R\). The family is computable if
the Fourier coefficients of \(g\) are algebraic.
\end{lemma}
\begin{proof}
Choose a positive rational \(R\) larger than the sum of the absolute
values of the Fourier coefficients. Since \(R+g>0\), its normalized
Haar \(L^k\)-norm tends to \(R+\max g>R\). Thus for some positive \(k\),
\[
 \CT\bigl((R+g)^k\bigr)>R^k.
\]
For every nonzero Fourier exponent \(h\) of this power, include the
hyperplane \(h\cdot v=0\). Off their union all nonconstant terms have
zero long-time average on \(tv\), by integration of \(e(t h\cdot v)\).
The average of the power exceeds \(R^k\), proving the assertion.
In the algebraic case one can find \(k\) by exact comparison.
\end{proof}

\begin{prop}[Sublevels and right gaps]\label{prop:gap}
For every \(\lambda\in\R\) there are \(G>\lambda\) and a finite
family \(\V\) of rational linear subspaces of \(\R^n\) such that
\begin{equation}\label{eq:gap}
 \{a:A(a)\le\lambda\}=\{a:A(a)<G\}
 =\bigcup_{V\in\V}V .
\end{equation}
\end{prop}
\begin{proof}
For \(\lambda<0\) take \(G=0\) and the empty family. Otherwise prove the
claim inside each rational space \(V\) by induction on its dimension,
starting with the zero space. If \(u_B\le\lambda\), keep \(V\) and
choose any \(G>\lambda\). If \(u_B>\lambda\), choose
\(\lambda<q<u_B\). Lemma~\ref{lem:open} applied to \(F_B-q\) puts every
point of \(V\) with peak at most \(q\) in one of finitely many proper
subspaces \(BH\). Apply the induction hypothesis to each, and take
the union of the returned families. The minimum of \(q\) and all the
returned gap endpoints works for \(V\). Now take \(V=\R^n\).
\end{proof}

\begin{cor}\label{cor:integer}
For each \(n\ge1\),
\begin{equation}\label{eq:integer}
 M_n=\min_{b\in\Z_{>0}^n}\max_{0\le x\le 2\pi} S_b(x).
\end{equation}
The positive minimizing set is the positive part of a finite union of
rational linear spaces. Every space meeting the positive orthant in
this description contains a positive integer optimizer.
\end{cor}
\begin{proof}
With \(\lambda=M_n\), the definition of the infimum supplies a positive
tuple of peak less than \(G\). By \eqref{eq:gap} this tuple attains
the infimum. Rational points are dense in each of the returned spaces.
Take a positive rational point and clear denominators. The peak is
unchanged, and an integer wave is \(2\pi\)-periodic.
\end{proof}

We shall also use the following consequence. If all positive integer
tuples with peak at most \(\lambda\) lie on finitely many rational lines,
so do all positive real tuples with that bound. Indeed each positive
real point in \eqref{eq:gap} is a limit of positive rational points in
the same space, and a finite union of lines is closed.

\begin{prop}[One-variable evaluation]\label{prop:peak}
For \(b\in\Z_{>0}^n\), let \(T_j,U_j\) be the Chebyshev polynomials of
the first and second kinds, respectively. Put
\[
 D_b(X)=\sum_j b_jT_{b_j}(X),\qquad
 P_b(X)=(1-X^2)\left(\sum_j U_{b_j-1}(X)\right)^2 .
\]
Then
\begin{equation}\label{eq:critical}
 A(b)^2=\max\{P_b(x):-1\le x\le1,\ D_b(x)=0\}.
\end{equation}
In particular, \(M_n\) is a positive real algebraic number.
\end{prop}
\begin{proof}
We have \(D_b(\cos t)=S_b'(t)\) and \(P_b(\cos t)=S_b(t)^2\).
A maximum of the periodic wave is stationary, and oddness makes its
square the maximum of the squared wave. Conversely each root in the
display gives a value of that square. Since \(D_b(1)=\sum b_j>0\),
there are only finitely many roots. This derivative at the origin
also proves positivity. Apply Corollary~\ref{cor:integer}.
\end{proof}

\section{Moment approximation and stabilization}\label{sec:mom}

For a finite trigonometric sum \(P\) on \(\R\), let
\(\mathcal M P=\lim_{T\to\infty}T^{-1}\int_0^T P(t)\,dt\).
This mean picks out the zero frequency, also when the frequencies
are incommensurable. Set \(N_r(a)=(\mathcal M S_a^{2r})^{1/(2r)}\).

\begin{lemma}[Compression of short relations]\label{lem:box}
For \(a\in\pos^n\) and an integer \(m\ge1\), there exists
\(b\in\{1,\ldots,nm^{n-1}\}^n\) such that
\[
 \sgn(h\cdot b)=\sgn(h\cdot a)
 \quad\text{for all } h\in\Z^n\text{ with }\norm h_1\le m .
\]
\end{lemma}
\begin{proof}
For each such row \(h\) with \(h\cdot a\ge0\), impose on \(x\) the
constraint \(h\cdot x\ge\mathbf 1_{\{h\cdot a>0\}}\).
These finitely many constraints hold at a sufficiently large positive
multiple of \(a\). They include \(x_i\ge1\), and both signs of every
vanishing row occur. Minimize \(\sum_i x_i\) on this polyhedron and
take a vertex of the compact minimizing face. The active rows there
span \(\R^n\), since otherwise a small perturbation in both directions
orthogonal to them would contradict extremality.

Choose \(n\) independent active rows, forming a matrix \(U\). Then
\(Ux\in\{0,1\}^n\). By Cramer's rule \(b=|\det U|x\) is integral.
Expand each replacement determinant down its replaced column.
Hadamard's bound gives absolute value at most \(m^{n-1}\) for each
minor, including the empty minor when \(n=1\). Thus \(1\le b_i\le
nm^{n-1}\), and all required signs agree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mom}]
In the expansion of \((2S_a)^{2r}\) every frequency is \(h\cdot a\)
with \(\norm h_1\le2r\). Lemma~\ref{lem:box} with \(m=2r\) preserves
precisely which terms contribute to the mean. For the resulting \(b\),
\begin{equation}\label{eq:ident}
 N_r(a)=N_r(b)=\tfrac12 W_r(b)^{1/(2r)}.
\end{equation}
The sign in \eqref{eq:score} is \(i^{-2r}\). Consequently \(L_{n,r}\)
is the least possible moment norm. The \(r\)-th power of \(S_a\)
has at most \((2r+1)^n\) distinct frequencies, since each coordinate
of its exponent vector lies between \(-r\) and \(r\). Combining equal
frequencies, Cauchy--Schwarz and orthogonality for \(\mathcal M\) give
\[
 A(a)^{2r}\le(2r+1)^n\mathcal M |S_a|^{2r}.
\]
Thus \(N_r(a)\le A(a)\le\rho_{n,r}N_r(a)\). Taking infima yields
\eqref{eq:moment}, since \(\rho_{n,r}\to1\) for fixed \(n\).

Suppose first that \(A(a)=M_n\). Compress \(a\) as above. We have
\(a\in V_r(b)\) and \(N_r(b)\le M_n\le\rho_{n,r}L_{n,r}\).
Raising to the power \(2r\) shows that \(b\) passes the cutoff in
\eqref{eq:V}. This proves coverage at every order.

Conversely, every retained \(b\) satisfies the uniform estimate
\begin{equation}\label{eq:factor2}
 A(b)\le \rho_{n,r}N_r(b)\le\rho_{n,r}^{\,2} L_{n,r}.
\end{equation}
The right side tends to \(M_n\). Use \eqref{eq:gap} at \(\lambda=M_n\)
and fix a finite system of integer defining rows for each space there.
For all sufficiently large \(r\), the right side of \eqref{eq:factor2}
is less than \(G\), and all the chosen rows have length at most \(2r\).
Each retained \(b\) belongs to one of these spaces, and every defining
row for that space occurs among the relations of \(b\) in \eqref{eq:V}.
Hence \(V_r(b)\) is contained in the same space. This proves the
asserted stabilization, uniformly in \(a\), and the all-orders criterion.
\end{proof}

\begin{cor}[An exact stopping test]\label{cor:stop}
Suppose \(c=M_n\) has been certified. For every retained \(b\) at order
\(r\), choose an integer matrix \(K_b\) with real column space \(V_r(b)\).
Stop at the first order for which
\begin{equation}\label{eq:upper}
 \max_{\theta}F_{K_b}(\theta)\le c\qquad
 \text{for all retained }b .
\end{equation}
This test terminates and the rows in \eqref{eq:V} give the complete
answer at that order.
\end{cor}
\begin{proof}
The inequality for a matrix \(K\) is equivalent to \(A(Kv)\le c\)
for every real \(v\). One direction follows by restriction to lines,
and the other by lifting any phase to \(v\) and evaluating at \(2\pi\).
The end of the preceding proof gives the bound on the entire space,
including points outside the positive orthant. Thus the test eventually
passes. Coverage at every order makes the first pass sufficient.
For exact comparison, write each unit complex coordinate as \(x+iy\)
with \(x^2+y^2=1\) and use \(x-iy\) for its inverse. The inequality
is a real polynomial decision problem over the algebraic numbers
\cite{BPR}.
\end{proof}

\section{A finite descent for the exact value}\label{sec:descent}

The convergence in \eqref{eq:moment} gives certified approximations to
any prescribed precision. To obtain an exact stopping rule for the
value itself, we analyze circles on a torus. In the notation of
\eqref{eq:torus} keep only nodes whose open cone
\(C_B=\{v\in\R^d:Bv>0\}\) is nonempty. Such a cone contains an integer
point, and \(u_B>0\) by differentiation along that direction. Define
\[
 m(B)=\inf_{v\in C_B\cap\Z^d} A(Bv).
\]
In multiplicative coordinates \(z_i=e(\theta_i)\), use the Laurent
polynomial
\[
 f(z)=\frac1{2i}\sum_{j=1}^n(z^{b_j}-z^{-b_j}),\qquad
 z^h=\prod_{\ell=1}^d z_\ell^{h_\ell}.
\]
Its restriction to the unit torus is \(F_B\). Write \(u=u_B\) and let
\(Z=\{z\in(\C^\times)^d:f(z)=u\}\). Real quantifier elimination computes
\(u\) as an isolated real algebraic number by the circle equations
in Corollary~\ref{cor:stop}.

One simple observation will be used twice. For \(v\in C_B\cap\Z^d\)
and any \(z\in(\C^\times)^d\), the Laurent polynomial
\(t\mapsto f(z_1t^{v_1},\ldots,z_dt^{v_d})\) has zero constant
coefficient, since \(b_j\cdot v>0\) for all \(j\). Thus
\begin{equation}\label{eq:notranslate}
 \text{no translate of the complex one-parameter subgroup of \(v\)
 is contained in \(Z\).}
\end{equation}

\subsection{The smooth case}
Take a squarefree part \(D\) of \(u-f\) in the Laurent ring over the
algebraic numbers. Smoothness below refers to the reduced hypersurface
\(D=0\), since \(u-f\) itself may vanish to higher order.

\begin{lemma}\label{lem:sign}
If \(D=0\) has a smooth point on the unit torus, one can compute
finitely many proper rational hyperplanes such that every admissible
integer direction outside their union has peak \(u\).
\end{lemma}
\begin{proof}
The involution \(P^*(z)=\overline{P(\bar z^{-1})}\) fixes \(u-f\),
so it permutes the irreducible factors up to units. Consequently
\(D^*=\alpha z^\beta D\), with \(\beta\in\Z^d\) and
\(|\alpha|=1\) by applying the involution twice. Choose a nonzero
algebraic \(s\) with \(s/\bar s=\alpha\), for instance \(1+\alpha\)
if \(\alpha\ne-1\) and \(i\) otherwise. Then
\[
 H(z)=s z^\beta D(z_1^2,\ldots,z_d^2)
 \quad\text{satisfies}\quad H^*=H .
\]
It is real on the unit torus. At a lift of the smooth point its
complex differential is nonzero, since squaring is locally invertible.
The real tangent space of the unit torus spans the complex tangent
space over \(\C\). Thus the real restriction has nonzero derivative
there, and \(H\) takes both signs.

Use the union of the lists from Lemma~\ref{lem:open} for \(H\) and
\(-H\). A circle avoiding the listed restrictions contains a zero
of \(H\) by continuity. Squaring that point gives a point of \(Z\)
on the same circle, as required.
\end{proof}

\subsection{The singular case}
If the preceding hypothesis fails, every maximizing point lies in
\[
 X=\Sing(D=0)=\{D=z_1\partial_1D=\cdots=z_d\partial_d D=0\}.
\]
This complex algebraic set has dimension at most \(d-2\).
Indeed in characteristic zero no irreducible factor of a squarefree
polynomial divides all its partial derivatives. The same statement
holds after inverting the coordinates. The presence of a smooth unit
point can be decided by real polynomial tests.

A point of the unit torus is called torsion if all its coordinates
are roots of unity. We shall decide in Section~\ref{sec:torsion}
whether every admissible integer circle contains a torsion point of
\(Z\). In the complementary case the following implication is crucial.

\begin{lemma}[Strict improvement]\label{lem:slice}
Suppose all unit points of \(Z\) lie in \(X\) as above, and an admissible
integer circle misses every torsion point of \(Z\). Then an admissible
integer circle has peak strictly less than \(u\).
\end{lemma}
\begin{proof}
Write \(v_0\) for a primitive direction of the given circle, oriented
so that \(Bv_0>0\). We first find a connected two-dimensional subtorus
containing this circle whose complexification meets \(X\) in a finite
set. In the current torus of dimension \(d'>2\), the characters
annihilating \(v_0\) form a lattice of rank \(d'-1\). For each
positive-dimensional irreducible component \(Y\) of the current
intersection with \(X\), the characters in this lattice that are
identically one on \(Y\) span a proper rational subspace. Otherwise
their common kernel would be a finite union of translates of the
\(v_0\)-subgroup, by integer diagonalization. Irreducibility and
positive dimension would force \(Y\) to equal such a translate,
contradicting \eqref{eq:notranslate}.

Choose a primitive character outside the finitely many proper spans
and pass to its connected kernel. It preserves the circle and lowers
the dimension of every positive-dimensional component by at least
one. Repeating \(d-2\) times gives the desired two-torus, including
the case \(d=2\) with no cuts.

Extend \(v_0\) to a lattice basis \((v_0,w)\) of this torus.
Let \(L\ge1\) be divisible by the orders of the torsion points of the
finite unit-torus intersection with \(X\). Consider
\begin{equation}\label{eq:perturb}
 v_k=(1+kL)v_0+Lw,\qquad k=1,2,\ldots .
\end{equation}
These directions are primitive and eventually admissible. Their
points of order dividing \(L\) coincide with those of the \(v_0\)-circle,
by reduction modulo \(L\). Hence none of the listed torsion points
is met. Two distinct circles in this family intersect only in torsion
points, since their direction matrix has nonzero integer determinant.
Each remaining point of the finite intersection therefore excludes at
most one \(k\). Some admissible circle avoids the entire maximizing
set. Compactness makes the inequality of the peaks strict.
\end{proof}

\subsection{The recurrence and its depth}
If \(d=1\), each admissible direction covers the whole parameter circle,
so return \(u_B\). In higher dimension use Lemma~\ref{lem:sign} when
applicable. In the singular case, if all admissible circles hit torsion
at the maximizing level, return \(u_B\). Otherwise Lemma~\ref{lem:slice}
allows us to enumerate admissible primitive vectors until
Proposition~\ref{prop:peak} yields one with peak \(c'<u_B\). In this
case take \(E=E(F_B-c')\) from Lemma~\ref{lem:open}. Outside \(E\)
all peaks exceed \(c'\), so the witness itself belongs to a child.

In either splitting case denote the finite list of hyperplanes by \(E\).
For \(H\in E\), let \(B|_H\) be \(B\) multiplied by a matrix of basis
columns of \(H\cap\Z^d\). Then
\begin{equation}\label{eq:rec}
 m(B)=\min\bigl(\{u_B\}\cup
 \{m(B|_H):H\in E,\ H\cap C_B\ne\varnothing\}\bigr).
\end{equation}
In the smooth case all directions outside the children attain \(u_B\).
In the strict-improvement case at least one child has infimum at most
\(c'\) and no outside direction can lower it. These statements prove
\eqref{eq:rec} in both cases. A child with nonempty cone contains a
positive integer frequency tuple by rational density and dilation.

Starting at \(I_n\), each restriction preserves full column rank and
lowers the number of columns by one. A branch of \(k\) restrictions
therefore has dimension \(n-k\), which is positive at every retained
node. This proves the bound \(k\le n-1\). The auxiliary intersections in
Lemma~\ref{lem:slice} serve only to prove existence. Finite
branching and this depth bound make the recurrence finite once the
torsion decision has been supplied.

\section{Torsion on a level set}\label{sec:torsion}

We supply the decision needed in \eqref{eq:rec}. In this section the
level may be any positive real algebraic number \(c\), and
\(Z_c=\{z:f(z)=c\}\). Assume \(C_B\ne\varnothing\).
A torsion coset is a translate of a connected subtorus by a torsion
point. We work on the compact torus unless explicitly indicated.

\begin{lemma}\label{lem:coset}
One can compute finitely many torsion cosets contained in \(Z_c\)
whose union contains all its torsion points.
\end{lemma}
\begin{proof}
Set \(J=2if\) and let \(p\) be the minimal polynomial of \(2ic\) over
\(\Q\). The Laurent polynomial \(J\) has integer coefficients and is
nonconstant. Collect like terms to obtain
\(p(J)=\sum_{\ell=1}^m d_\ell z^{u_\ell}\ne0\) with
\(d_\ell\in\Q^\times\). At a torsion zero, partition these terms into
minimal vanishing subsums. By Mann's theorem \cite{Mann}, in a block
of size \(s\) the ratios of the roots of unity have orders dividing
\(\prod_{p'\le s,\ p'\ {\rm prime}}p'\).

Enumerate the finitely many partitions. In each block fix an anchor
\(\ell_0\) and enumerate the possible ratios
\(\xi_\ell=z^{u_\ell-u_{\ell_0}}\) with \(\xi_{\ell_0}=1\), retaining
only choices satisfying \(\sum_{\ell\ {\rm in\ block}}d_\ell\xi_\ell=0\).
Smith normal form solves the simultaneous character equations and
decomposes any nonempty solution into finitely many connected torsion
cosets. On each coset \(p(J)=0\), so \(J\) is constant by connectedness.
Test at a torsion representative and retain the coset exactly when
this constant is \(2ic\). Every torsion point of \(Z_c\) was included
by its partition.
\end{proof}

The bound from Mann's theorem concerns ratios within a block. A
positive-dimensional coset can contain points of arbitrarily large
order. See also Aliev and Smyth \cite{AS} for a general constructive
treatment of torsion cosets.

\begin{prop}\label{prop:torsion}
It is decidable whether some \(v\in C_B\cap\Z^d\) has a circle
containing no torsion point of \(Z_c\).
\end{prop}
\begin{proof}
Write the compact cosets of Lemma~\ref{lem:coset} in additive form
\[
 A_j\theta=\beta_j\pmod{\Z^{s_j}},\qquad
 \beta_j\in(\Q/\Z)^{s_j},\qquad q_j=\ord(\beta_j).
\]
Here \(A_j\) is an integer matrix with independent rows, and \(q_j>1\)
because the identity has wave value zero. Fix one coset, omitting \(j\).
For an admissible \(v\) we have \(z=Av\ne0\). Otherwise the coset
would contain a translate of the circle of \(v\), impossible by the
zero constant coefficient argument in \eqref{eq:notranslate} at
level \(c\).

Put \(e_0=z/\gcd_i|z_i|\). By B\'ezout's identity the parametrization
\(t\mapsto te_0\) of the image circle is injective on \(\T\).
A point of order \(q\) therefore occurs precisely at a parameter
\(r/q\) with \(\gcd(r,q)=1\). The circle meets the coset exactly when
\begin{equation}\label{eq:cong}
 q\widetilde\beta\equiv r e_0\pmod q
 \quad\text{for some }r\in(\Z/q\Z)^\times ,
\end{equation}
where \(\widetilde\beta\) is a rational lift. Such a meeting lifts to
a rational time on the original circle, so it gives a torsion point.

By the Chinese remainder theorem a miss of a coset is witnessed by
a prime power \(p^k\Vert q\) at which \eqref{eq:cong} fails for every
unit. Let \(s=\min_i v_p(z_i)\), with \(v_p(0)=+\infty\). Modulo
\(p^k\), the vector \(z/p^s\) differs from \(e_0\) by a unit.
For simultaneous avoidance, assign a witnessing prime to each coset.
There are only finitely many assignments.

For any one prime, read the base-\(p\) digits of a common vector \(v\)
from least significant to most significant. For each row \(a\) of each
assigned matrix, a vector digit \(D\in\{0,\ldots,p-1\}^d\) and carry
\(w\) give the emitted digit and next carry
\[
 (w+a\cdot D)\bmod p,\qquad
 \left\lfloor (w+a\cdot D)/p\right\rfloor .
\]
Starting at zero the carries stay within \(\pm(\norm a_1+1)\).
For a coset ignore the initial zero vector digits of \(Av\), then
store \(k\) digits starting with its first nonzero vector digit.
They give \(z/p^s\bmod p^k\), so the assigned miss can be checked
and its verdict stored. These bounded data form a finite directed
graph. Reachability decides whether a finite digit prefix witnesses
every assigned miss for this prime.

An avoiding \(v\) supplies such prefixes, since all \(A_jv\) are
nonzero. Conversely, combine accepting prefixes for the separate
primes by the Chinese remainder theorem. The resulting congruence
class meets \(C_B\), since dilating a ball in this open cone gives
balls of arbitrarily large radius. Each assigned miss persists under
every extension of its prefix. This proves the decision procedure,
including the vacuous assignment for an empty list of cosets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Compute \(m(I_n)\) by \eqref{eq:rec} using
Proposition~\ref{prop:torsion}. This is \(M_n\) by
Corollary~\ref{cor:integer}. At a node returning \(u_B\), all its
admissible circles attain that value, so any admissible integer
direction supplies a witness. If the value is smaller, select a
child attaining the minimum and lift its witness. Thus a minimizing
tuple can be recovered by back substitution. Proposition~\ref{prop:peak}
and real root isolation give the polynomial and interval.
Apply Corollary~\ref{cor:stop} to this exact value. Each returned
system contains the positive tuple that generated it. The depth
bound was proved after \eqref{eq:rec}.
\end{proof}

\section{The first four minima}\label{sec:small}

For \(n=1\) every positive frequency has peak one. For \(n=2\)
consider a primitive sorted pair \((p,q)\). At the \(q\) points in a
period where \(\sin(qx)=1\), the phases \(px\) are equally spaced
modulo \(2\pi\). Hence \(A(p,q)\ge1+\cos(\pi/q)\), which exceeds
\(8/(3\sqrt3)\) for \(q\ge4\). The pairs \((1,1),(1,2),(2,3)\) exceed
\(8/(3\sqrt3)\) at \(\pi/2,\pi/3,\pi/5\), respectively. For \((1,3)\)
the wave is \(4s(1-s^2)\) with \(s=\sin x\), giving the asserted peak.
Corollary~\ref{cor:integer} and the observation following it give the
real classification.

\begin{theorem}\label{thm:small}
The sublevel sets for three and four positive real frequencies satisfy
\begin{align*}
 A(a)\le 2 &\quad\Longleftrightarrow\quad a\sim(1,3,7),\\
 A(a)\le 12/5 &\quad\Longleftrightarrow\quad a\sim(1,3,7,17).
\end{align*}
In particular these are the unique minimizing shapes in their
respective dimensions.
\end{theorem}

\begin{proof}
We give the finite computations in some detail to specify a
reproducible certificate. It suffices to restrict the search to sorted
primitive positive integer tuples by Proposition~\ref{prop:gap}.
The accompanying arithmetic scripts
implement the enumerations below.

\smallskip\noindent
\emph{A moment test.}
Use \((\alpha,\beta)=(1,16)\) in dimension three and \((25,576)\)
in dimension four. For even \(k\ge2\) put
\[
 \Delta_k(a)=\mathcal M\bigl(\alpha(2S_a)^k-\beta(2S_a)^{k-2}\bigr).
\]
The respective sublevel hypotheses force \(\Delta_k(a)\le0\).
Let \(w_0(h)=\mathbf1_{\{h=0\}}\) on \(\Z^n\) and
\(w_{j+1}(h)=\sum_i(w_j(h-e_i)+w_j(h+e_i))\).
Writing each sine as a difference of exponentials yields
\begin{equation}\label{eq:walk}
 \Delta_k(a)=\sum_{h\cdot a=0}d_k(h),\qquad
 d_k(h)=(-1)^{\sum_i h_i/2}
       \bigl(\alpha w_k(h)-\beta w_{k-2}(h)\bigr)
\end{equation}
on the even-parity support \(\norm h_1\le k\), with \(d_k=0\) elsewhere.
Indeed a walk of length \(k\) to \(h\) has \((k-\sum h_i)/2\) negative
steps. Their signs together with \(i^{-k}\) give the displayed factor.

\smallskip\noindent
\emph{Three frequencies.}
Here \(d_{10}(0)=456876\). If the relations of length at most ten span
a line, their contributions sum to \(\sum_{j=-10}^{10}d_{10}(jh)\)
for its primitive generator \(h\). Enumerating
\(h_1\le h_2\le h_3\), \(h_1<0<h_3\), \(\norm h_1\le10\),
\(\gcd_i|h_i|=1\) gives 155 rows and minimum line sum 1596.
Consequently two independent short relations are necessary. Their
cross product is proportional to \(a\), and each component has absolute
value at most \(10^2\). Primitivity therefore gives \(a_3\le100\).
The enumeration in this box leaves exactly the following triples
with \(\Delta_{10}\le0\).
\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Tuple & \(\Delta_{10}\) & Higher moment test\\
\midrule
\((1,2,5)\)&\(-12328\)&\(\Delta_{20}=472999296\)\\
\((1,3,7)\)&\(-25904\)&\\
\((1,7,9)\)&\(-5284\)&\(\Delta_{12}=16396\)\\
\bottomrule
\end{tabular}
\end{center}
The two positive entries exclude both competitors.

\smallskip\noindent
\emph{Four frequencies.}
Here \(d_6(0)=31232>0\). Thus some nonzero relation has \(d_6(h)<0\).
It must have both signs. Divide these rows by their contents and
identify permutations and overall signs to obtain ten possible first
relations. For each primitive representative \(h\) take the first even
\(k=2,4,\ldots,12\) with \(\sum_{j=-k}^k d_k(jh)>0\).
Nine have \(k=6\), with smallest sum \(3056\). The remaining row
\((-1,-1,-1,1)\) has \(k=12\) and sum \(33523392\).
There must be a second relation \(h'\) independent of \(h\) with
\(d_k(h')<0\).

Enumerate those mixed-sign second rows and normalize each nonzero
exterior product \(h\wedge h'\) by the gcd of its six coordinates,
overall sign and coordinate permutations. This identifies 443
distinct two-dimensional kernels up to permutation. Of these, 302
meet the positive orthant. For this test, the nonnegative cone in
a plane is pointed and its boundary rays have a zero coordinate.
It contains a strictly positive point exactly when the sum of its
nonnegative ray generators is strictly positive.

For each retained plane choose a Gauss-reduced basis \(x,y\) of
its full integer lattice. In angular coordinates put
\[
 f_0(s,t)=\sum_{j=1}^4\sin(x_js+y_jt),\qquad
 E_0=\norm x_2^2+\norm y_2^2.
\]
On a \(64\times64\) equispaced grid a certified lower bound \(L\)
for \(\max f_0\) is at least \(2.497057\) in each plane. Write a
primitive tuple as \(a=px+qy\), so \(\gcd(p,q)=1\). Its lifted
circle consists of the lines \(-qs+pt\in2\pi\Z\). One passes within
\(\pi/\sqrt{p^2+q^2}\) of a maximizer. At that point of maximum
the gradient vanishes, and the absolute second derivative in any
unit direction is at most \(E_0\). Taylor's theorem gives
\begin{equation}\label{eq:disk}
 A(a)\ge L-\frac{\pi^2 E_0}{2(p^2+q^2)},\qquad
 A(a)\le\frac{12}5\ \Longrightarrow\
 p^2+q^2\le\left\lfloor\frac{5E_0}{L-12/5}\right\rfloor .
\end{equation}
Enumerating these disks yields \(14497\) distinct sorted positive
primitive tuples. For each successive grid discard a tuple if a
certified lower sample of its wave exceeds \(12/5\).
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Grid order &128&256&512&1024\\
\midrule
Tuples remaining &614&113&25&1\\
\bottomrule
\end{tabular}
\end{center}
The survivor is \((1,3,7,17)\). All grid bounds use the following
rational rule. Fold an angle to \(\pm2\pi j/N\) with
\(0\le j\le N/4\), retaining the sign of its sine. Evaluate the signed
degree-nine sine Taylor polynomial at \(z=2(3.14159)j/N\), subtract
\(z^{11}/11!+10^{-5}\), and round down to a multiple of \(10^{-6}\).
The error bound follows from the alternating series and
\(3.14159<\pi<3.14160\).

\smallskip\noindent
\emph{The winning values.}
The two surviving waves have the form
\(\sin t\,Q_j(\sin^2t)\) for \(j=3,4\). Direct expansion gives
\begin{align*}
 Q_3(y)&=11-60y+112y^2-64y^3,\\
 Q_4(y)&=28-876y+11536y^2-71872y^3+239360y^4\\
 &\hspace{12mm}{}-452608y^5+487424y^6-278528y^7+65536y^8 .
\end{align*}
Set \(R_j(y)=Q_j(y)+2yQ_j'(y)\). Apart from endpoints, the extrema
of \(sQ_j(s^2)\) on \([0,1]\) occur at \(s=\sqrt y\) with \(R_j(y)=0\).
The following integers \(m\) specify disjoint intervals
\(10^{-d}(m,m+1)\). Each has opposite endpoint signs for \(R_j\).
The number of intervals equals the degree, so this lists every root.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
\(j\)& \(d\) & Left endpoint numerators \(m\)\\
\midrule
3&6& \(79542,\ 401358,\ 769098\)\\
4&9& \(14971392,\ 73882373,\ 183805633,\ 367784101,\)\\
 && \(562753617,\ 714788762,\ 856782401,\ 975231717\)\\
\bottomrule
\end{tabular}
\end{center}
For an interval \((l,r)\), enclose \(Q_j\) between \(L_Q,U_Q\) by
summing the lower and upper endpoint bounds of each signed monomial.
Then \(yQ_j(y)^2\le r\max(|L_Q|,|U_Q|)^2\). For \(j=3\) this is
below \(1.9^2\) except on the first interval, and for \(j=4\) it is
below \(2.39^2\) except on the seventh. On the exceptional intervals
\(L_Q>0\) and \(l L_Q^2\) exceeds the respective separating square,
while the upper bounds are below \(2^2\) and \((12/5)^2\).
The endpoint magnitudes are at most one. Oddness now proves that both
survivors satisfy their required bounds, completing the classification.
\end{proof}

More explicitly, let \(y_3,y_4\) be the unique roots of \(R_3,R_4\)
in \(10^{-9}(m,m+1)\) for \(m=79542620,856782401\), respectively.
Then
\begin{equation}\label{eq:small}
 M_j=\sqrt{y_j}\,Q_j(y_j),\qquad j=3,4.
\end{equation}
Rational bisection gives the intervals in Section~\ref{sec:intro}.
Eliminating \(y\) between \(R_j(y)=0\) and \(X^2=yQ_j(y)^2\)
gives polynomials of degrees six and sixteen, respectively. For
example, \(M_3\) is the root in the indicated interval of
\[
 823543X^6-5848836X^4+11016808X^2-2576816.
\]

\section{Formal verification and effective search}\label{sec:formal}

The mathematical descent above selects a level at each node and returns
a minimum. The Lean~4 program implements a second route to the same
answer. It fixes a candidate level, searches for a certificate of its
optimality, and then computes the equality set by \eqref{eq:upper}.
We describe the correspondence, since the distinction between a
convergent formula and an exact stopping rule matters here.

\subsection{Certifying the lower bound}
At a node \(B\) the obligation at level \(c\) is
\[
 A(Bv)\ge c \qquad(v\in\Z^d,\ Bv>0).
\]
A torsion hit at level \(c\) on every admissible circle discharges
the obligation. Otherwise a local certificate gives finitely many
nonzero rows whose kernels cover every possible counterexample.
The checker accepts such a split precisely when it validates the
local data and accepts all children. The two kinds of split use an
open inequality and a sign-changing factor, respectively. The formal
sign argument uses a reference direction and polynomial elimination
in an additional coordinate. It proves the implication needed by
the checker independently of the complex-geometric slicing proof in
Lemma~\ref{lem:slice}.

For a fixed algebraic \(c>0\), let \(T(n,c,K)\) denote the root check
allowing local proposal codes below \(K\). The formalized completeness
statement is
\begin{equation}\label{eq:lower}
 (\exists K\ge0\ \ T(n,c,K)=\mathrm{true})\quad
 \Longleftrightarrow\quad c\le M_n .
\end{equation}
The program uses exact representations in \(\Q(c)\) and \(\Q(c,i)\).
At a line it still checks the local data, but all further proper
restrictions have zero image and hence no admissible tuples. For each
\(K\), including unsuccessful attempts, imposing the \(n-1\) depth
budget preserves the Boolean answer.

Enumerate pairs consisting of an index for a positive integer tuple
\(b\) and a cap \(K\), using a bijection \(\Z_{\ge0}\simeq\Z_{\ge0}^2\).
Test \eqref{eq:lower} at \(c=A(b)\). Each attempt is finite. For an
optimizer some cap succeeds, and at the first success the inequalities
\(M_n\le A(b)\le M_n\) certify the tuple. Pairing the searches ensures
that a nonoptimal candidate cannot delay all later candidates
indefinitely.

\subsection{Algebraic comparison at equality}
To implement \eqref{eq:upper}, the program constructs a nonzero
rational polynomial vanishing at the maximum of a matrix wave.
In Cartesian circle coordinates \(w=(x_1,y_1,\ldots,x_d,y_d)\),
let \(P\) be the wave polynomial and \(Q=\sum_j(x_j^2+y_j^2-1)^2\).
The formalization uses the stationary equations of
\(tP-Q-t^2\sum_i w_i^{2N}\) and verifies identities of the form
\[
 t^e\bigl(q(P)+tW\bigr)=\sum_i U_i
 \bigl(2Nt^2 w_i^{2N-1}-t\,\partial_i P+\partial_i Q\bigr),
 \qquad q\in\Q[X]\setminus\{0\}.
\]
At a stationary point with \(t>0\) the right side vanishes, so
\(q(P)+tW=0\). The formal development constructs a sequence of these
points with \(t\downarrow0\) converging to a constrained maximizer.
The limit gives \(q(\max P)=0\), where the maximum is taken on the
product of circles. Existence of suitable polynomial data is itself a
theorem of the development. A proposed identity of degree at most
\(D\) is verified by exact evaluations on the grid \(0,\ldots,D\)
in each variable, using polynomial interpolation.

Rational enclosures from finer phase grids isolate the required root.
To compare two maxima, isolate the first among the distinct real roots
of the product of their annihilating polynomials. Disjoint enclosures
give a strict order. If the enclosure for the second lies inside the
isolating interval for the first, they are equal. This handles the
case of equality even for different annihilating polynomials.

\subsection{An example of the stopping criterion}
The two-frequency case illustrates the difference between minimizing a
moment and certifying an equality set. Here \(H=4r\). At \(r=2\)
the minimum score is 28, attained at \((1,3),(2,6)\) and their swaps.
Yet the cutoff \(25\cdot28=700\) retains all 64 ordered pairs.
In particular \(V_2(1,4)=\R^2\), since the shortest nonzero relation
has length five. The test \eqref{eq:upper} fails.

A separate integer computation gives the first successful order for
this particular test. Expand \((X-X^{-1}+Y-Y^{-1})^{2r}\) once for
each \(1\le r\le33\). For a coprime pair \((a,b)\), sum its coefficients
at exponents \(t(b,-a)\), \(|t|\le 2r/(a+b)\), and multiply by
\((-1)^r\). This gives \eqref{eq:score} by substitution. At every
order through 32 the pair \((1,2)\) survives, and its value at
\(\pi/3\) is \(\sqrt3>M_2\). At order 33 precisely the 88 pairs
\((m,3m),(3m,m)\), \(1\le m\le44\), survive. Their short relations
cut out exactly the two minimizing lines. Thus the first pass occurs
at \(r=33\). This computation concerns the general filter, while
the Lean solver uses the explicit two-frequency theorem.

\subsection{Scope and reproducibility}
For each positive \(n\), the Lean correctness
theorem proves that the integer tuple attains the original real
infimum, the polynomial and interval specify that value uniquely,
and the returned systems characterize every positive real minimizer
in both directions. The following declarations are in the
\texttt{SinSum} namespace.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Assertion & Lean declaration\\
\midrule
Integer minimum & \texttt{original\_integer\_minmax}\\
Sublevels and gaps & \texttt{finite\_rational\_sublevels}\\
Moment formula and equality & \texttt{general\_solution}\\
Geometric depth bound & \texttt{ManuscriptDepth.root\_depth\_le}\\
Depth-limited check & \texttt{RawLower.checkWithDepth\_eq\_bounded}\\
Eventual upper test & \texttt{Moments.upperTest\_eventually}\\
Small sublevels & \texttt{three\_sublevel\_iff}, \texttt{four\_sublevel\_iff}\\
Complete solver & \texttt{SymbolicSolution.solve\_correct}\\
\bottomrule
\end{tabular}
\end{center}

The project fixes Lean~4.24.0 and the Mathlib revision. The audit of 75 public declarations lists only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
In the project directory, \texttt{lake exe cache get}
followed by \texttt{python verify.py} replays the development.
The Lean project is separate from this submission. The \texttt{anc/}
directory of the source archive contains three Python scripts.
Two reproduce the enumerations of
Section~\ref{sec:small}, and the third checks the moment calculation
above. The four-term script requires NumPy. The formal proofs of
the small cases are independent of the scripts.

For example, \mbox{\texttt{lake env lean -{}-run Run.lean 3}} evaluates
the three-term case after the build. The solver prints
coefficients in ascending order and one alternative system per line.
For \(n=1,2,3,4\) it uses explicit proved answers and returns
\(1,2,6,24\) systems, respectively. The general searches apply for all
larger \(n\). The depth bound controls nested restrictions alone.
The number of local proposals and the \(H^n\) entries in a moment box
can make the calculation very large.

\section*{Use of artificial intelligence}
Jia Chiyue posed the problem and directed the project. OpenAI Codex
developed the mathematical arguments, wrote the Lean formalization
and the Python verification scripts, and drafted the manuscript.
Lean checked the formal statements and proofs. The exposition,
references, and Python scripts lie outside the scope of that check.

\end{document}